%% file: site-meanfield.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage{booktabs,array,enumitem}
\usepackage{xurl}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Mean-field critical behaviour of site percolation on nonamenable quasi-transitive graphs},pdfauthor={Yan Ru Pei},pdfkeywords={site percolation, mean-field critical behaviour, triangle condition, critical exponents, exponential decay of connectivity, nonamenable graphs, quasi-transitive graphs, operator norm}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist{itemsep=1pt,topsep=3pt}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\cB}{\mathcal B}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\sA}{\mathsf A}
\newcommand{\sB}{\mathsf B}
\newcommand{\sC}{\mathsf C}
\newcommand{\sS}{\mathsf S}
\newcommand{\Adj}{\mathrm{Adj}}
\newcommand{\Ex}{\mathrm{Ex}}
\newcommand{\Rev}{\mathrm{Rev}}
\newcommand{\Fd}{\mathrm{Fd}}
\newcommand{\lr}{\leftrightarrow}
\newcommand{\pre}{\preccurlyeq}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\dint}{\operatorname{dist}_{\mathrm{int}}}
\newcommand{\radint}{\operatorname{rad}_{\mathrm{int}}}
\newcommand{\radext}{\operatorname{rad}_{\mathrm{ext}}}
\newcommand{\ptwo}{p_{2\to2}}
\newcommand{\pexp}{p_{\exp}}
\newcommand{\chimax}{\chi_{\max}}
\newcommand{\chimin}{\chi_{\min}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\splitat}[1]{\mathbin{\square_{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Aut}{Aut}
\title{Mean-field critical behaviour of site percolation\\on nonamenable quasi-transitive graphs}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
For Bernoulli site percolation on every connected, locally finite, nonamenable quasi-transitive graph we prove that the critical behaviour is mean-field. The triangle condition holds at \(p_c\). As \(p\uparrow p_c\) the expected cluster size is of order \((p_c-p)^{-1}\); as \(p\downarrow p_c\) the percolation probability is of order \(p-p_c\), and it vanishes at \(p_c\). At \(p_c\) the cluster of a vertex has at least \(n\) vertices with probability of order \(n^{-1/2}\), and intrinsic radius, or extrinsic radius, at least \(n\) with probability of order \(n^{-1}\). All comparison constants are uniform over vertices. We also prove \(p_c<p_{2\to2}\le p_{\exp}\), with the explicit bound \(T_p(x,y)\le e\lVert T_p\rVert\exp(-p\operatorname{dist}(x,y)/(e\lVert T_p\rVert))\) on the two-point function for every \(p<p_{2\to2}\); this bound holds for site percolation on every connected, locally finite graph. The input is the boundedness of the critical two-point operator on \(\ell^2\), proved in our earlier paper on nonuniqueness of site percolation. The bond analogues are known, but site percolation is not bond percolation on any graph, and several steps of the bond proofs change. Open paths that meet at a site are split by conditioning that site open, at the cost of a factor \(1/p\) in Reimer's inequality. The upper bound on the susceptibility comes from an \(\ell^2\) bound on an escape sum, adapted from Godin's Cauchy--Schwarz argument; it uses no smallness of the triangle diagram. Hutchcroft's generalised Dewan--Muirhead inequality is applied to site percolation through a perfect matching, and the Kozma--Nachmias regeneration argument runs with site explored sets.
\end{abstract}
\input{sec1-introduction}
\input{sec2-preliminaries}
\input{sec3-splitting}
\input{sec4-susceptibility}
\input{sec5-volume}
\input{sec6-intrinsic}
\input{sec7-extrinsic}
\input{sec8-proofs}
\appendix
\input{appA-routine}
\clearpage

\input{references}
\end{document}

%% file: sec1-introduction.tex
\section{Introduction}\label{sec:intro}

\subsection{Site percolation and the operator threshold}\label{sec:intro-setting}

Let \(G=(V,E)\) be a connected, locally finite graph. In Bernoulli site percolation with parameter \(p\in[0,1]\), each vertex is \emph{open} with probability \(p\) and \emph{closed} otherwise, independently of all other vertices; \(\Pp_p\) denotes the law. The \emph{cluster} \(C_x\) of a vertex \(x\) is the set of vertices joined to \(x\) by a path all of whose vertices, endpoints included, are open; in particular \(C_x=\emptyset\) when \(x\) is closed. The two-point function
\[
T_p(x,y)=\Pp_p(y\in C_x)
\]
is a symmetric kernel on \(V\) with \(T_p(x,x)=p\). We write \(\chi_v(p)=\E_p|C_v|\) for the susceptibility and \(\theta_v(p)=\Pp_p(|C_v|=\infty)\) for the percolation probability, and consider the thresholds
\[
p_c=\inf\{p:\Pp_p(\text{some cluster is infinite})>0\},\qquad
\ptwo=\sup\{p:\norm{T_p}<\infty\},
\]
where \(\norm{T_p}\) is the norm of \(T_p\) as an operator on \(\ell^2(V)\) with counting measure, and
\[
\pexp=\sup\bigl\{p:\ \text{there are }A<\infty,\ a>0\text{ with }T_p(x,y)\le Ae^{-a\dist(x,y)}\text{ for all }x,y\in V\bigr\},
\]
the exponential-connectivity threshold of~\cite[Section~2]{H20}, in the formulation of~\cite[Section~1.3]{OAINU}. The graph \(G\) is \emph{quasi-transitive} if \(\Aut(G)\) has finitely many orbits on \(V\); its degrees are then bounded. It is \emph{nonamenable} if
\[
h_V(G)=\inf\Bigl\{\frac{|\partial A|}{|A|}:\ A\subseteq V,\ 0<|A|<\infty\Bigr\}>0,
\qquad \partial A=\{y\notin A:\ y\sim a\text{ for some }a\in A\}.
\]

Benjamini and Schramm conjectured that \(p_c<p_u\) for percolation on every nonamenable quasi-transitive graph~\cite{BS96}. Hutchcroft proposed the stronger \(L^2\) boundedness conjecture \(p_c<\ptwo\)~\cite[Conjecture~1.3]{H20}, which is implied by \(\norm{T_{p_c}}<\infty\) and implies \(p_c<p_u\), and showed that the operator bound has strong consequences. A bounded \(T_{p_c}\) gives the \emph{triangle condition} at \(p_c\), since \(\nabla_{p_c}(v)=T_{p_c}^3(v,v)\le\norm{T_{p_c}}^3\)~\cite[p.~4]{H20}; every \(p<\ptwo\) has exponentially decaying connection probabilities~\cite[Theorem~2.2]{H20}; and, when \(p_c<\ptwo\), the extrinsic radius of a critical cluster has tail of order \(n^{-1}\)~\cite[Theorem~3.1]{H20}. Under the triangle condition the classical theory gives the mean-field values of the critical exponents: Aizenman and Newman for the susceptibility~\cite{AN84}, Barsky and Aizenman for the percolation probability and the cluster volume~\cite{BA91}, and Kozma and Nachmias for the intrinsic radius~\cite{KN09}. Quasi-transitive forms of these results are discussed in~\cite[Section~1]{H20}; see also~\cite{H22a,H22b}. All of these proofs are written for bond percolation.

For bond percolation the operator bound \(\norm{T_{p_c}}<\infty\), together with \(p_c<\ptwo\le p_u\), was proved on every nonamenable quasi-transitive graph in~\cite[Theorem~1.1]{OAINU}, and~\cite[Corollary~1.3]{OAINU} deduces from it the triangle condition, the mean-field laws and \(p_c<\ptwo\le\pexp\). For site percolation the operator bound is~\cite[Theorem~1.1]{SNU}, our companion paper. That paper does not claim the site forms of the bond deductions~\cite[Section~8]{SNU}. The present paper supplies them.

A separate argument is needed because site percolation is more general than bond percolation. Bond percolation on \(G\) is site percolation on the line graph of \(G\)~\cite[Corollary~1.2]{SNU}, but no reduction in the other direction is available. The bond proofs cut an open path at a vertex into two edge-disjoint pieces, count pivotal edges, and explore clusters one edge at a time; each of these steps changes for sites. For site percolation on \(\Z^d\) in high dimensions, Heydenreich and Matzke~\cite{HM20} proved the triangle condition by the lace expansion and derived mean-field exponents from it.

\subsection{Main results}\label{sec:results}

For a vertex set \(D\subseteq V\), write \(\dint^D(x,y)\) for the graph distance between \(x\) and \(y\) in the subgraph of \(G[D]\) induced by the open vertices of \(D\), with \(\dint=\dint^V\); it is infinite unless \(x\) and \(y\) are open and \(y\in C_x\). The intrinsic and extrinsic radii of a cluster are
\[
\radint(C_x)=\sup\{\dint(x,y):y\in C_x\},\qquad \radext(C_x)=\sup\{\dist(x,y):y\in C_x\},
\]
with \(\sup\emptyset=-\infty\). The triangle diagram is \(\nabla_p(v)=\sum_{x,y\in V}T_p(v,x)T_p(x,y)T_p(y,v)\). We write \(f\asymp g\) if \(cg\le f\le Cg\) on the stated one-sided neighbourhood, or for all \(n\ge n_0\), with constants \(0<c\le C<\infty\) and a neighbourhood or \(n_0\) that depend only on \(G\).

\begin{theorem}\label{thm:main}
Let \(G\) be an infinite, connected, locally finite, quasi-transitive graph with \(h_V(G)>0\), and consider Bernoulli site percolation on \(G\).
\begin{enumerate}[label=(\alph*)]
\item\label{it:triangle} \emph{Triangle condition.} \(\nabla_{p_c}(v)\le\norm{T_{p_c}}^3<\infty\) for every \(v\in V\). With the convention \(\tau(x,x)=1\), that is \(\tau=T_{p_c}+(1-p_c)I\), also \(\sum_{x,y}\tau(v,x)\tau(x,y)\tau(y,v)\le(\norm{T_{p_c}}+1)^3\).
\item\label{it:exponents} \emph{Mean-field critical behaviour.} Uniformly in \(v\in V\),
\begin{align}
\chi_v(p)&\asymp(p_c-p)^{-1} &&\text{as }p\uparrow p_c, \label{eq:chi}\\
\theta_v(p)&\asymp p-p_c &&\text{as }p\downarrow p_c,\quad\text{and }\theta_v(p_c)=0, \label{eq:theta}\\
\Pp_{p_c}(|C_v|\ge n)&\asymp n^{-1/2} &&\text{as }n\to\infty, \label{eq:vol}\\
\Pp_{p_c}(\radint(C_v)\ge n)&\asymp n^{-1} &&\text{as }n\to\infty, \label{eq:radint}\\
\Pp_{p_c}(\radext(C_v)\ge n)&\asymp n^{-1} &&\text{as }n\to\infty. \label{eq:radext}
\end{align}
\item\label{it:expdecay} \emph{Exponential decay.} \(p_c<\ptwo\le\pexp\), and for every \(0<p<\ptwo\) and all \(x,y\in V\),
\begin{equation}\label{eq:expdecay}
T_p(x,y)\le e\norm{T_p}\exp\Bigl(-\frac{p\,\dist(x,y)}{e\norm{T_p}}\Bigr).
\end{equation}
In particular \(T_{p_c}(x,y)\) decays exponentially in \(\dist(x,y)\), and so does \(T_p\) for every \(p\in(p_c,\ptwo)\), where infinite clusters exist.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main} is the special case of the following conditional statement in which the operator bound is supplied by~\cite[Theorem~1.1(1)]{SNU}.

\begin{theorem}\label{thm:conditional}
\begin{enumerate}[label=(\roman*)]
\item\label{it:general} Let \(G\) be a connected, locally finite graph. For site percolation on \(G\), every \(p\in(0,1]\) with \(\norm{T_p}<\infty\) and all \(x,y\in V\), the bound~\eqref{eq:expdecay} holds. Hence \(\ptwo(G)\le\pexp(G)\).
\item\label{it:cond} Let \(G\) be an infinite, connected, locally finite, quasi-transitive graph such that site percolation on \(G\) satisfies \(\norm{T_{p_c}}<\infty\). Then the conclusions~\ref{it:triangle}--\ref{it:expdecay} of Theorem~\ref{thm:main} hold.
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:main}
\begin{enumerate}[label=(\arabic*)]
\item The constants in~\eqref{eq:chi}--\eqref{eq:radext} depend only on \(G\): through the maximal degree, the number of vertex orbits, \(p_c\), \(\norm{T_{p_c}}\) and the constants of~\cite{AV08}. In the bond statement~\cite[Corollary~1.3]{OAINU} they may also depend on \(v\).
\item Parts~\ref{it:triangle} and~\ref{it:expdecay} are the site forms of Hutchcroft's Conjectures~1.2 and~2.1 in~\cite{H20} on nonamenable quasi-transitive graphs; the bond forms are in~\cite[Corollary~1.3]{OAINU}. The open triangle condition holds as well (Remark~\ref{rem:open-triangle}).
\item The vanishing \(\theta_v(p_c)=0\) is not new. For nonamenable graphs with a unimodular automorphism group it goes back to Benjamini, Lyons, Peres and Schramm~\cite{BLPS99a}, \cite[Theorem~1.3]{BLPS99b} (see~\cite[Theorem~8.21]{LP16}, where the site case is treated as similar to the bond case), and for site percolation on every quasi-transitive graph of exponential growth with \(p_c<1\) it is~\cite[Theorem~1.1, case~(2)]{Pei26} (see~\cite[Lemma~2.4]{SNU}). Corollary~\ref{cor:theta-upper} derives it again from the operator bound alone.
\item Theorem~\ref{thm:conditional}\ref{it:general} is the site form of~\cite[Theorem~2.2 and Remark~2.3]{H20}. The bond bound there has prefactor \(2\norm{T_p}\) and rate \(1/(e\norm{T_p})\); the factor \(p\) in our rate comes from the splitting of Lemma~\ref{lem:split}.
\item We do not address the amplitudes of~\eqref{eq:chi}--\eqref{eq:radext}, that is, ratio asymptotics with explicit constants.
\end{enumerate}
\end{remark}

\subsection{Overview of the proofs}\label{sec:overview}

Theorem~\ref{thm:main} follows from Theorem~\ref{thm:conditional}\ref{it:cond} and~\cite[Theorem~1.1(1)]{SNU}. Theorem~\ref{thm:conditional} is proved by site forms of the bond arguments cited above. Five of the changes are not routine.

\paragraph{1. Splitting at a shared open site (Lemma~\ref{lem:split}).} The bond proofs of exponential decay and of intrinsic ballisticity~\cite[Lemmas~2.5 and~3.4]{H20} cut an open path at a vertex \(x\) into two pieces that use disjoint sets of edges, and apply the van den Berg--Kesten or Reimer inequality. For sites the two pieces share the site \(x\). We condition \(x\) to be open: on \(\{0,1\}^{F\setminus\{x\}}\) the two pieces are disjoint witnesses, and Reimer's inequality~\cite{Rei00} gives the product bound at the price of a factor \(1/p\). In the exponential bound this changes the decay rate from \(1/(e\norm{T_p})\) to \(p/(e\norm{T_p})\) (Lemma~\ref{lem:sphere-split}, Proposition~\ref{prop:expdecay}).

\paragraph{2. The Aizenman--Newman bound without a triangle diagram (Lemma~\ref{lem:escape}, Proposition~\ref{prop:russo}).} The classical upper bound \(\chi\le C(p_c-p)^{-1}\) integrates a differential inequality \(d\chi/dp\ge c\chi^2\), whose proof uses tree-graph bounds and the smallness of the open triangle at large distances; see~\cite{AN84} and the account in~\cite[(1.6)]{H22b}. We take another route. Russo's formula, with closed pivotal sites, bounds the derivative of \(\chi_v\) from below by the expected escape sum \(\Phi_p(N[C_v])\) of the closed neighbourhood of the cluster, where \(\Phi_p(S)\) adds up the susceptibilities, in \(V\setminus S\), of the outer neighbours of \(S\). An \(\ell^2\) bound on the escape sum (Lemma~\ref{lem:escape}) then gives \(d\chi/dp\ge c\chi^2\) as soon as \(\chimin\ge2\norm{T_p}\). That bound transfers the Cauchy--Schwarz step that Hutchcroft~\cite[Proposition~3.1]{H22a} credits to A.~Godin from escape to infinity to escape from a finite set below \(p_c\). It needs only \(\norm{T_p}\le\norm{T_{p_c}}\), and no smallness of the triangle diagram. The open triangle condition does hold here (Remark~\ref{rem:open-triangle}), so the classical route is also available; ours avoids a site form of the Aizenman--Newman diagrammatic bound.

\paragraph{3. A perfect matching for Hutchcroft's Theorem~3.1 (Proposition~\ref{prop:dm}).} Hutchcroft's generalised Dewan--Muirhead inequality~\cite[Theorem~3.1]{H22b}, which extends~\cite[Proposition~2.10]{DM23}, is stated for Bernoulli bond percolation on a weighted graph. Its statement and proof concern only the product measure on the edge set. Site percolation on \(V\) is bond percolation on the perfect matching \(H_V\) with one edge \(e_x\) for each site \(x\), at \(\beta=-\log(1-p)\). The exploration of \(C_v\) up to \(n\) vertices queries at most \(1+d(|C_v|\wedge n)\) sites. With the susceptibility bound this gives the volume tail \(n^{-1/2}\) and \(\theta(p_c+\varepsilon)\le C\varepsilon\), as in~\cite[(3.8)]{H22b}.

\paragraph{4. Kozma--Nachmias for sites (Theorem~\ref{thm:radint-upper}).} The regeneration argument of Kozma and Nachmias~\cite[proof of Theorem~1.2(ii)]{KN09} needs only the volume tail and a supremum of the one-arm probability over subgraphs. For sites we take the supremum over induced subgraphs with the root conditioned open, explore intrinsic balls with the site explored set \(\{w\}\cup N_D[\cB_{j-1}]\), and continue in the domain \((D\setminus\Ex_j)\cup\{x\}\). The conditioning costs a factor \(1/p_c\) in the volume term.

\paragraph{5. Intrinsic ballisticity (Lemma~\ref{lem:int-split}, Proposition~\ref{prop:int-decay}).} Hutchcroft's proof of the extrinsic radius law~\cite[Theorem~3.1]{H20} rests on exponential decay, in operator norm, of the kernel \(\Pp_p(n\le\dint(u,w)<\infty)\)~\cite[Proposition~3.2]{H20}, which follows from a splitting inequality~\cite[Lemma~3.4]{H20}. For sites we split an open geodesic at its \(n\)-th site \(x\) and witness the first piece by the explored set \(\Ex_{n-1}\) of Section~\ref{sec:radint}. The events involved are not monotone, so we use Lemma~\ref{lem:split}, that is, Reimer's inequality rather than that of van den Berg and Kesten.

\medskip
The remaining steps are routine: the triangle bound by Tonelli's theorem~\cite[p.~4]{H20}; the lower bound on \(\chi\) by sprinkling~\cite[Lemma~2.9]{SNU}; the lower bound on \(\theta\) from Antunović and Veselić~\cite{AV08}, whose sharpness theory covers site percolation; the lower bound on the volume tail from a second-moment bound; the lower bound on the intrinsic radius by thinning~\cite[Proposition~4.2]{H22a}; and the lower bound on the extrinsic radius from item~5. Table~\ref{tab:route} lists where each claim is proved and which bond argument it adapts. No line-graph or subdivision device is used.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l p{0.30\textwidth} p{0.43\textwidth}@{}}
\toprule
Claim & Proved in & Method; source adapted or cited \\
\midrule
\ref{it:triangle} & Prop.~\ref{prop:triangle} & Tonelli; \cite[p.~4]{H20}, \cite[Section~10]{OAINU} \\
\ref{it:expdecay}, Thm~\ref{thm:conditional}\ref{it:general} & Lemma~\ref{lem:sphere-split}, Prop.~\ref{prop:expdecay}, Cor.~\ref{cor:expdecay} & split at a shared open site; \cite[Lemma~2.5, Prop.~2.4, Thm~2.2]{H20} \\
\eqref{eq:chi} lower & Prop.~\ref{prop:chi-lower} & sprinkling; \cite[Lemma~2.9]{SNU}, \cite[Prop.~5]{AV08} \\
\eqref{eq:chi} upper & Lemma~\ref{lem:escape}, Prop.~\ref{prop:russo}, Thm~\ref{thm:chi-upper} & \(\ell^2\) escape bound in Russo's formula; \cite[Prop.~3.1]{H22a} \\
\eqref{eq:vol}, \eqref{eq:theta} upper & Prop.~\ref{prop:dm}, Cors~\ref{cor:vol-upper}--\ref{cor:theta-upper} & perfect matching; \cite[Thm~3.1, (3.8)]{H22b} \\
\eqref{eq:theta} lower & Prop.~\ref{prop:theta-lower} & \cite[Props~11 and~23]{AV08}; Harris's inequality \\
\eqref{eq:vol} lower & Prop.~\ref{prop:vol-lower} & second moment~\cite[Lemma~2.5]{SNU}; upper tail \\
\eqref{eq:radint} upper & Thm~\ref{thm:radint-upper} & site regeneration; \cite[Thm~1.2(ii)]{KN09} \\
\eqref{eq:radint} lower & Cor.~\ref{cor:radint-lower}, Lemma~\ref{lem:thinning} & thinning; \cite[Prop.~4.2]{H22a} \\
\eqref{eq:radext} & Lemma~\ref{lem:int-split}, Prop.~\ref{prop:int-decay}, Thm~\ref{thm:radext} & Reimer at a shared site; \cite[Lemma~3.4, Prop.~3.2, Thm~3.1]{H20} \\
\bottomrule
\end{tabular}
\caption{Where each part of Theorem~\ref{thm:main} is proved.}
\label{tab:route}
\end{table}

\subsection{Organisation}

Section~\ref{sec:prelim} fixes conventions and states the inputs. Section~\ref{sec:split} proves the splitting lemma, exponential decay and the triangle condition. Sections~\ref{sec:chi}--\ref{sec:radext} prove the mean-field laws in the order susceptibility, volume and percolation probability, intrinsic radius, extrinsic radius, under the standing assumption \(\norm{T_{p_c}}<\infty\). Section~\ref{sec:assembly} assembles the proofs of Theorems~\ref{thm:main} and~\ref{thm:conditional} and lists what changes for sites. Appendix~\ref{app:routine} contains the routine estimates.

%% file: sec2-preliminaries.tex
\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions}\label{sec:conventions}

\paragraph{Graphs.} \(G=(V,E)\) is connected and locally finite; \(\dist\) is its graph metric and \(B(x,n)=\{y:\dist(x,y)\le n\}\). We write \(y\sim x\) for adjacency, \(\Adj\) for the adjacency kernel, \(\partial A\) for the outer vertex boundary of \(A\subseteq V\) and \(N[A]=A\cup\partial A\). Site percolation depends only on adjacency: removing loops and identifying parallel edges changes neither the vertex set, the adjacency relation, the metric and \(h_V\), nor any of the site quantities below, and every automorphism of \(G\) acts on the simple graph so obtained~\cite[Section~2.1]{SNU}. \emph{From now on \(G\) is simple.} When \(G\) is quasi-transitive, \(d\) denotes its maximal degree.

\paragraph{Percolation.} Configurations are \(\omega\in\{0,1\}^V\), with \(1\) meaning open, and \(\Pp_p\) is the product Bernoulli(\(p\)) law. A \emph{domain} is a vertex set \(D\subseteq V\) with its induced subgraph \(G[D]\). The cluster \(C^D_x\) is the set of vertices joined to \(x\) by an open path inside \(D\); it is empty if \(x\notin D\) or \(x\) is closed, and \(C_x=C^V_x\). We write \(x\lr y\) if \(y\in C_x\) and ``\(x\lr y\) in \(D\)'' if \(y\in C^D_x\). Put
\[
T^D_p(x,y)=\Pp_p(y\in C^D_x),\quad \chi^D_x(p)=\E_p|C^D_x|,\quad \chimax(p)=\sup_x\chi_x(p),\quad \chimin(p)=\inf_x\chi_x(p),
\]
with \(T_p=T^V_p\) and \(\chi_x=\chi^V_x\). For a closed vertex \(z\), the set \(\hat C_z=\{z\}\cup\bigcup_{a\sim z}C_a\) is the cluster of \(z\) after opening it. The intrinsic distances \(\dint^D\) and radii \(\radint,\radext\) are as in Section~\ref{sec:results}. Since \(\dist\le\dint\), \(\radext\le\radint\); and \(\{\radint(C_x)\ge n\}\subseteq\{x\text{ open}\}\) for \(n\ge0\).

\paragraph{Thresholds.} \(p_c\), \(\ptwo\) and \(\pexp\) are as in Section~\ref{sec:intro-setting}, and \(\nabla_p(v)=T_p^3(v,v)\). Since \(T_p\) is entrywise nondecreasing in \(p\), (K1) below gives \(\norm{T_p}<\infty\) for every \(p<\ptwo\) and \(\norm{T_p}\le\norm{T_q}\) for \(p\le q\).

\subsection{Kernels}\label{sec:kernels}

A \emph{kernel} is a function \(K:V\times V\to[0,\infty]\). We write \(K\pre K'\) if \(K(x,y)\le K'(x,y)\) for all \(x,y\), and \(KK'\) for the matrix product, a \([0,\infty]\)-valued sum. Following~\cite[p.~3]{H20} we put
\[
\norm{K}=\sup\{\norm{Kf}_2:\ f\ge0,\ \norm{f}_2\le1\}\in[0,\infty]
\]
on \(\ell^2(V)\) with counting measure; for a bounded symmetric nonnegative kernel this is the operator norm. We use:
\begin{enumerate}[label=(K\arabic*)]
\item \(K\pre K'\) implies \(\norm{K}\le\norm{K'}\);
\item \(\norm{KK'}\le\norm{K}\norm{K'}\), since \((KK')f=K(K'f)\) for \(f\ge0\) by Tonelli's theorem;
\item \(K(x,y)=\ip{\delta_x}{K\delta_y}\le\norm{K}\), and \(\sum_{x\in S,\,y\in S'}K(x,y)\le\norm{K}|S|^{1/2}|S'|^{1/2}\) for finite \(S,S'\subseteq V\);
\item a symmetric kernel with all row sums at most \(b\) has norm at most \(b\) (Schur's test); in particular \(\norm{\Adj}\le d\);
\item \(\norm{\sum_kK_k}\le\sum_k\norm{K_k}\) for countably many kernels \(K_k\).
\end{enumerate}
The row-sum norm \(R(K)=\sup_x\sum_yK(x,y)\) is also monotone and submultiplicative, and \(R(T_p)=\chimax(p)\).

\subsection{Inputs}\label{sec:inputs}

We use the following statements as stated. The first three are from our companion paper~\cite{SNU}; their numbering is that of the posted version.

\begin{theorem}[{\cite[Theorem~1.1(1)]{SNU}}]\label{thm:snu}
Let \(G\) be an infinite, connected, locally finite, quasi-transitive graph with \(h_V(G)>0\). For Bernoulli site percolation on \(G\),
\(\sup_{0\le p<p_c}\norm{T_p}_{2\to2}=\norm{T_{p_c}}_{2\to2}<\infty\).
\end{theorem}

\begin{lemma}[{\cite[Lemma~2.5]{SNU}}]\label{lem:snu-tools}
Let \(G\) be simple with degrees at most \(d\), and let \(\kappa_p=((1+d)/p)^2\)~\cite[(2.1)]{SNU}. Increasing nonnegative functions of the site bits are positively correlated, and increasing events with disjoint finite open witnesses satisfy the van den Berg--Kesten inequality. For all \(x,y,z\) and every domain \(D\),
\[
\Pp_p(x\lr y,\ x\lr z\text{ in }D)\le\kappa_p\sum_wT^D_p(x,w)T^D_p(w,y)T^D_p(w,z).
\]
In particular \(\E_p|C_x|^2\le\kappa_p\chimax(p)^3\).
\end{lemma}

The first two assertions are Harris's inequality~\cite{Har60} and the van den Berg--Kesten inequality~\cite{vdBK85} for site variables. The proof in~\cite[Appendix~A]{SNU} uses only that \(G\) is simple with degrees at most \(d\).

\begin{lemma}[{\cite[Lemma~2.9]{SNU}}]\label{lem:sprinkling}
For \(0\le p,a\le1\), entrywise,
\[
T_{p+(1-p)a}\pre T_p+\sum_{j\ge1}a^j\,(I+T_p\Adj)\bigl[\Adj(I+T_p\Adj)\bigr]^{j-1}(I+\Adj T_p).
\]
If \(T_p\) is bounded and \(ad(1+d\norm{T_p})<1\), the left side is bounded. In particular, if \(p_c<1\), boundedness of \(T_{p_c}\) implies \(p_c<\ptwo\).
\end{lemma}

The entrywise inequality is proved in~\cite[Appendix~A]{SNU} for every simple graph with degrees at most \(d\).

\paragraph{Sharpness for site percolation.} Antunović and Veselić~\cite{AV08} extend the Aizenman--Barsky method~\cite{AB87} to all quasi-transitive graphs, for bond and for site percolation. Their site model works with the \emph{modified cluster} \(\tilde C_x\), the set of vertices joined to \(x\) by a path all of whose vertices except possibly \(x\) are open, so that \(\tilde C_x\) does not depend on \(\omega(x)\)~\cite[Section~6]{AV08}. Since \(C_x=\tilde C_x\) on \(\{x\text{ open}\}\) and \(C_x=\emptyset\) otherwise,
\begin{equation}\label{eq:modified}
\Pp_p(|C_x|=n)=p\,\Pp_p(|\tilde C_x|=n)\qquad(n\in\{1,2,\dots\}\cup\{\infty\}),
\end{equation}
so the critical values of the two notions coincide, \(\E_p|C_x|=p\,\E_p|\tilde C_x|\) and \(\theta_x(p)=p\,\Pp_p(|\tilde C_x|=\infty)\). Page numbers below refer to arXiv:0707.1089v3.

\begin{theorem}[Antunović--Veselić~\cite{AV08}]\label{thm:av}
Let \(G\) be an infinite, connected, locally finite, quasi-transitive graph, and consider site percolation.
\begin{enumerate}[label=(\roman*)]
\item\label{it:av-sharp} \cite[Theorem~2]{AV08}: \(p_T=p_c\), where \(p_T=\sup\{p:\E_p|C_x|<\infty\}\). Hence \(\chimax(p)<\infty\) for \(p<p_c\).
\item\label{it:av-div} \cite[Proposition~5]{AV08}: \(\E_p|C_x|\to\infty\) as \(p\uparrow p_T\), for every \(x\).
\item\label{it:av-theta} \cite[Propositions~11 and~23]{AV08}: let \(F\) contain one vertex of each orbit. For every \(q'\in(p_c,1)\) there is \(d_0>0\) with
\[
\sum_{x\in F}\Pp_p(|\tilde C_x|=\infty)\ge d_0(p-p_c)\qquad\text{for all }p\in[p_c,q'].
\]
\end{enumerate}
\end{theorem}

In~\ref{it:av-sharp}, \cite[Section~2]{AV08} states that the results of that section hold equally for site and for bond percolation, and \(\chimax(p)\) is a maximum over the finitely many orbits. In~\ref{it:av-theta}, \cite[Proposition~11]{AV08} identifies \(\lim_{h\downarrow0}M(\beta,h)\) with \(\sum_{x\in F}\Pp_\beta(|\tilde C_x|=\infty)\), and \cite[Proposition~23]{AV08} gives \(\lim_{h\downarrow0}M(\beta,h)\ge d_0(\beta-\beta_T)\) for \(\beta\in[\beta_T,\beta']\). In the site model sites are open with probability \(p=1-e^{-\beta}\). Since \(d\beta/dp=(1-p)^{-1}\in[1,(1-q')^{-1}]\) on \([0,q']\), a bound linear in \(\beta-\beta_T\) is equivalent to one linear in \(p-p_c\), whichever variable the site statement is read in.

The authors write out the proof of Proposition~23 for bonds and treat sites by noting that the site inequality~(50) (p.~21) ``replaces (46) but has the same form''. We record why this suffices. With \(p=1-e^{-\beta}\) one has \((e^\beta-1)\partial_\beta=p\,\partial_p\), so the site inequality~(36) becomes~(50), which is the bond inequality~(46) with \(\beta\) replaced by \(p\); its coefficient is at most \(p'=1-e^{-\beta'}\) on the relevant range. Besides the form of the inequality, the integration of~(46) over \([\beta_T,\beta_1]\times[u_1,u_2]\) on p.~21 uses four facts: the monotonicity of the finite-volume order parameter \(M^{\Lambda_l}\) in both variables (Proposition~10, finite-volume form), the limit \(l\to\infty\) (Proposition~15), Proposition~11, and Lemma~22 at the critical point. Section~6 (p.~17) transfers Propositions~10, 11 and~15 to the site model, and the site case of Lemma~22 is proved explicitly through the site inequality~(43) (p.~20). The site form of Proposition~23 therefore holds as stated.

\paragraph{The generalised Dewan--Muirhead inequality.} A \emph{weighted graph} \((V',E',J)\) is a countable graph with weights \(J_e\ge0\) such that \(\sum_{e\in E^\to_v}J_e<\infty\) for every vertex \(v\), where \(E^\to_v\) is the set of oriented edges leaving \(v\); Bernoulli-\(\beta\) percolation retains each edge \(e\) independently with probability \(1-e^{-\beta J_e}\), with law \(\Pp_\beta\)~\cite[p.~3]{H22b}. A \emph{decision tree} \(\mathsf T:\{0,1\}^{E'}\to(E')^*\) queries a fixed first edge and then, at each step, either halts or queries an edge chosen as a function of the bits already observed; it \emph{Borel-computes} a Borel set \(A\) if membership \(\omega\in A\) is a Borel function of the observed sequence of bits; and \(\Rev_\beta(\mathsf T,e)=\Pp_\beta(\mathsf T\text{ queries }e)\)~\cite[p.~16]{H22b}.

\begin{theorem}[{Hutchcroft~\cite[Theorem~3.1]{H22b}}]\label{thm:dm}
Let \(G=(V',E',J)\) be a countable weighted graph, let \(A\subseteq\{0,1\}^{E'}\) be a Borel set, and let \(\mathsf T\) be a decision tree that Borel-computes the event \(A\). Then
\[
|\Pp_{\beta_1}(A)-\Pp_{\beta_2}(A)|^2\le\frac{|\beta_1-\beta_2|^2}{\min\{\beta_1,\beta_2\}}\max\{\Pp_{\beta_1}(A),\Pp_{\beta_2}(A)\}\sum_{e\in E'}J_e\Rev_{\beta_1}(\mathsf T,e)
\]
for every \(\beta_1,\beta_2\ge0\).
\end{theorem}

The statement and its proof (the chain rule for relative entropy, the Bernoulli estimate~\cite[Lemma~3.3]{H22b} and the generalised Pinsker inequality~\cite[(3.2)]{H22b}) concern only the product measure on \(\{0,1\}^{E'}\); the graph structure plays no role.

\paragraph{Reimer's inequality.} For a finite set \(F\), events \(A,B\subseteq\{0,1\}^F\) and \(K\subseteq F\), put \([\omega]_K=\{\omega':\omega'|_K=\omega|_K\}\) and
\[
A\mathbin{\square}B=\{\omega:\ \text{there are disjoint }K,L\subseteq F\text{ with }[\omega]_K\subseteq A\text{ and }[\omega]_L\subseteq B\}.
\]

\begin{theorem}[Reimer]\label{thm:reimer}
For a finite set \(F\), every product probability measure \(\Pp\) on \(\{0,1\}^F\) and all events \(A,B\subseteq\{0,1\}^F\), \(\Pp(A\mathbin{\square}B)\le\Pp(A)\Pp(B)\).
\end{theorem}

Reimer~\cite{Rei00} proved this for the uniform measure, settling the conjecture of van den Berg and Kesten~\cite{vdBK85}; the extension to arbitrary product measures on \(\{0,1\}^F\), in particular to \(p\)-biased ones, is standard, see the review of Borgs, Chayes and Randall~\cite{BCR99}. For increasing \(A\) and \(B\) it is the van den Berg--Kesten inequality.

\subsection{Two elementary tools}\label{sec:tools}

The following two lemmas are proved in Appendix~\ref{app:routine}.

\begin{lemma}[Type comparison]\label{lem:types}
Let \(G\) be connected and quasi-transitive with vertex orbits \(O_1,\dots,O_h\), and put \(L=\max_{x\in V,\,j\le h}\dist(x,O_j)\), which is finite because \(\dist(x,O_j)\) depends only on the orbit of \(x\). For \(p\in(0,1]\) and all \(x,y\in V\),
\(\chi_x(p)\ge p^L\chi_y(p)\) and \(\theta_x(p)\ge p^L\theta_y(p)\). In particular \(\chimin(p)\ge p^L\chimax(p)\).
\end{lemma}

\begin{lemma}[Russo's formula, lower Dini form]\label{lem:russo}
Let \(A\subseteq\{0,1\}^V\) be an increasing event and \(p\in[0,1)\). Call \(z\in V\) \emph{pivotal} for \(A\) at \(\omega\) if \(\omega^z\in A\) and \(\omega_z\notin A\), where \(\omega^z\) and \(\omega_z\) are \(\omega\) with \(z\) set open and closed. Then
\[
\liminf_{\delta\downarrow0}\frac{\Pp_{p+\delta}(A)-\Pp_p(A)}{\delta}\ge\sum_{z\in V}\Pp_p(z\text{ is pivotal for }A).
\]
\end{lemma}

Lemma~\ref{lem:russo} is a one-sided form of Russo's formula~\cite{Rus81} that needs no finiteness of the set of relevant sites.

%% file: sec3-splitting.tex
\section{Splitting at a shared site, exponential decay and the triangle condition}\label{sec:split}

\subsection{The splitting lemma}

\begin{lemma}[Splitting at a shared open site]\label{lem:split}
Let \(F\subseteq V\) be finite, \(x\in F\), \(p\in(0,1]\), and let \(A_1,A_2\subseteq\{0,1\}^F\) be events contained in \(\{\omega(x)=1\}\). Let \(A_1\splitat{x}A_2\) be the set of configurations \(\omega\) with \(\omega(x)=1\) for which there are disjoint \(K_1,K_2\subseteq F\setminus\{x\}\) such that every \(\omega'\) with \(\omega'(x)=1\) and \(\omega'|_{K_i}=\omega|_{K_i}\) lies in \(A_i\), for \(i=1,2\). Then
\[
\Pp_p(A_1\splitat{x}A_2)\le\frac{\Pp_p(A_1)\Pp_p(A_2)}{p}.
\]
\end{lemma}

\begin{proof}
Write \(\omega=(\omega(x),\eta)\) with \(\eta\in\{0,1\}^{F\setminus\{x\}}\), and \(A'_i=\{\eta:(1,\eta)\in A_i\}\). Since \(A_i\subseteq\{\omega(x)=1\}\), \(\Pp_p(A_i)=p\,\Pp'(A'_i)\), where \(\Pp'\) is the product Bernoulli(\(p\)) measure on \(\{0,1\}^{F\setminus\{x\}}\). By definition, \(A_1\splitat{x}A_2=\{\omega(x)=1\}\times(A'_1\mathbin{\square}A'_2)\), the disjoint occurrence being taken in \(\{0,1\}^{F\setminus\{x\}}\). By independence and Theorem~\ref{thm:reimer},
\[
\Pp_p(A_1\splitat{x}A_2)=p\,\Pp'(A'_1\mathbin{\square}A'_2)\le p\,\Pp'(A'_1)\Pp'(A'_2)=\Pp_p(A_1)\Pp_p(A_2)/p.\qedhere
\]
\end{proof}

No monotonicity of \(A_1\) or \(A_2\) is needed. The lemma is used twice. In Lemma~\ref{lem:sphere-split} the events are connection events, and there the van den Berg--Kesten inequality would suffice; in Lemma~\ref{lem:int-split} one of the events, \(\{\dint(u,x)=n\}\), is not monotone.

\subsection{Exponential decay below \texorpdfstring{\(\ptwo\)}{p2->2}}

Following~\cite[Section~2]{H20}, for \(p\in[0,1]\) and \(n\ge0\) let
\[
\sC_{p,n}(u,v)=T_p(u,v)\one\{\dist(u,v)\ge n\},\qquad \sS_{p,n}(u,v)=T_p(u,v)\one\{\dist(u,v)=n\}.
\]
These kernels are symmetric, \(\sum_{r\ge0}\sS_{p,r}=T_p\), \(\sC_{p,0}=T_p\), and \(\sC_{p,n}\pre\sC_{p,m}\) for \(n\ge m\).

\begin{lemma}[Site form of {\cite[Lemma~2.5]{H20}}]\label{lem:sphere-split}
Let \(G\) be connected and locally finite, \(p\in(0,1]\) and \(r,m\ge0\). Then \(\sC_{p,r+m}\pre p^{-1}\sS_{p,r}\sC_{p,m}\).
\end{lemma}

\begin{proof}
Fix \(u,v\) with \(\dist(u,v)\ge r+m\) and \(R\ge0\), and put \(F=B(u,R)\). On \(\{u\lr v\text{ in }F\}\) choose a simple open path \(\gamma=(\gamma_0=u,\dots,\gamma_k=v)\) in \(F\). Along \(\gamma\), \(\dist(u,\gamma_i)\) changes by at most one per step, from \(0\) to at least \(r\); let \(i\) be the first index with \(\dist(u,\gamma_i)=r\) and \(x=\gamma_i\). Then \(\dist(x,v)\ge\dist(u,v)-r\ge m\). The sets \(K_1=\{\gamma_0,\dots,\gamma_{i-1}\}\) and \(K_2=\{\gamma_{i+1},\dots,\gamma_k\}\) are disjoint, open and avoid \(x\). If \(x\) is open, \(K_1\cup\{x\}\) contains an open path from \(u\) to \(x\) in \(F\), and \(K_2\cup\{x\}\) one from \(x\) to \(v\). Hence
\[
\{u\lr v\text{ in }F\}\subseteq\bigcup_x\bigl(\{u\lr x\text{ in }F\}\splitat{x}\{x\lr v\text{ in }F\}\bigr),
\]
the union over \(x\in F\) with \(\dist(u,x)=r\) and \(\dist(x,v)\ge m\). Both events lie in \(\{x\text{ open}\}\), so Lemma~\ref{lem:split} gives
\begin{align*}
\Pp_p(u\lr v\text{ in }F)&\le p^{-1}\sum_xT^F_p(u,x)\one\{\dist(u,x)=r\}\,T^F_p(x,v)\one\{\dist(x,v)\ge m\}\\
&\le p^{-1}(\sS_{p,r}\sC_{p,m})(u,v).
\end{align*}
Let \(R\to\infty\): \(\{u\lr v\}\) is the increasing union of the events \(\{u\lr v\text{ in }B(u,R)\}\). For \(\dist(u,v)<r+m\) the left side \(\sC_{p,r+m}(u,v)\) vanishes.
\end{proof}

The bond lemma~\cite[Lemma~2.5]{H20} splits \(\gamma\) into two edge-disjoint pieces through a vertex. For sites the two pieces share the site \(x\), which is why Lemma~\ref{lem:split} and the factor \(p^{-1}\) enter.

\begin{proposition}[Site form of {\cite[Proposition~2.4, Theorem~2.2 and Remark~2.3]{H20}}]\label{prop:expdecay}
Let \(G\) be connected and locally finite and let \(p\in(0,1]\) with \(\norm{T_p}<\infty\). Put \(n=\lceil e\norm{T_p}/p\rceil-1\); since \(\norm{T_p}\ge T_p(x,x)=p\), \(n\ge2\). Then for all \(k,N\ge0\) and \(x,y\in V\),
\[
\norm{\sC_{p,kn}}\le e^{-k}\norm{T_p},\qquad \norm{\sC_{p,N}}\le e\norm{T_p}e^{-N/n},\qquad
T_p(x,y)\le e\norm{T_p}\exp\Bigl(-\frac{p\,\dist(x,y)}{e\norm{T_p}}\Bigr).
\]
\end{proposition}

\begin{proof}
Write \(T=T_p\), \(\sC_j=\sC_{p,j}\) and \(\sS_j=\sS_{p,j}\). For \(k\ge0\) and \(0\le r\le n\), Lemma~\ref{lem:sphere-split} with \(m=kn\) gives \(\sC_{(k+1)n}\pre\sC_{kn+r}\pre p^{-1}\sS_r\sC_{kn}\). Averaging over the \(n+1\) values of \(r\),
\[
\sC_{(k+1)n}\pre\frac{1}{(n+1)p}\Bigl(\sum_{r=0}^n\sS_r\Bigr)\sC_{kn}\pre\frac{1}{(n+1)p}\,T\,\sC_{kn}.
\]
By (K1), (K2) and \(n+1\ge e\norm{T}/p\), \(\norm{\sC_{(k+1)n}}\le e^{-1}\norm{\sC_{kn}}\), and induction from \(\sC_0=T\) gives the first bound. For \(N\ge0\) let \(k=\lfloor N/n\rfloor\); then \(\sC_N\pre\sC_{kn}\), so \(\norm{\sC_N}\le e^{-k}\norm{T}\le e^{1-N/n}\norm{T}\). Finally \(T(x,y)=\sC_{\dist(x,y)}(x,y)\le\norm{\sC_{\dist(x,y)}}\) by (K3), and \(1/n\ge p/(e\norm{T})\) because \(n<e\norm{T}/p\).
\end{proof}

\begin{corollary}\label{cor:expdecay}
If \(p_c<\ptwo\), then \(p_c<\ptwo\le\pexp\) and~\eqref{eq:expdecay} holds for every \(0<p<\ptwo\); in particular at \(p=p_c\).
\end{corollary}

\begin{proof}
For \(p<\ptwo\), \(\norm{T_p}<\infty\) (Section~\ref{sec:conventions}), so Proposition~\ref{prop:expdecay} applies with \(A=e\norm{T_p}\) and \(a=p/(e\norm{T_p})>0\). Hence every \(p\in(0,\ptwo)\) has exponential decay, and \(\ptwo\le\pexp\).
\end{proof}

\subsection{The triangle condition}

\begin{proposition}\label{prop:triangle}
For every \(p\in[0,1]\) and \(v\in V\), \(\nabla_p(v)\le\norm{T_p}^3\). With \(\tau_p=T_p+(1-p)I\), also \(\sum_{x,y}\tau_p(v,x)\tau_p(x,y)\tau_p(y,v)\le(\norm{T_p}+1)^3\).
\end{proposition}

\begin{proof}
By Tonelli's theorem \(\nabla_p(v)=T_p^3(v,v)=\ip{\delta_v}{T_p(T_p(T_p\delta_v))}\le\norm{T_p}^3\) by (K2) and (K3). The same argument applies to \(\tau_p\), with \(\norm{\tau_p}\le\norm{T_p}+1\) by (K5).
\end{proof}

This is the implication recorded in~\cite[p.~4]{H20} and used in~\cite[Section~10]{OAINU}. Proposition~\ref{prop:expdecay} gives more: the \emph{open} triangle condition.

\begin{remark}[The open triangle condition]\label{rem:open-triangle}
Let \(p\in(0,1]\) with \(\norm{T_p}<\infty\), let \(n\) be as in Proposition~\ref{prop:expdecay}, and let \(x,y\in V\) with \(\dist(x,y)\ge3N\). For all \(a,b\in V\), \(\dist(x,a)+\dist(a,b)+\dist(b,y)\ge3N\), so at least one of the three distances is at least \(N\). Hence, writing \(T=T_p\) and \(\sC_N=\sC_{p,N}\),
\[
T^3(x,y)\le(\sC_NTT+T\sC_NT+TT\sC_N)(x,y)\le3\norm{\sC_N}\norm{T}^2\le3e\norm{T}^3e^{-N/n}
\]
by (K2), (K3), (K5) and Proposition~\ref{prop:expdecay}. In particular, if \(\norm{T_{p_c}}<\infty\), then \(\sup\{T^3_{p_c}(x,y):\dist(x,y)\ge r\}\to0\) as \(r\to\infty\); the same holds for \(\tau_{p_c}\), since \(\tau_{p_c}\) and \(T_{p_c}\) agree off the diagonal and \(\norm{\tau_{p_c}}\le\norm{T_{p_c}}+1\). Thus under the hypothesis of Theorem~\ref{thm:conditional}\ref{it:cond}, and so on every graph of Theorem~\ref{thm:main}, the open triangle condition holds at \(p_c\). The classical derivation of the susceptibility upper bound~\cite{AN84}, in the form described in~\cite[(1.6)]{H22b}, which needs exactly this input, is therefore available for sites once its diagrammatic bound is proved for site percolation. Section~\ref{sec:chi} gives an alternative route that does not need that bound.
\end{remark}

%% file: sec4-susceptibility.tex
\section{The susceptibility}\label{sec:chi}

\paragraph{Standing assumptions for Sections~\ref{sec:chi}--\ref{sec:radext}.} \(G\) is an infinite, connected, simple, quasi-transitive graph with maximal degree \(d\), and site percolation on \(G\) satisfies
\[
M:=\norm{T_{p_c}}<\infty.
\]
Then \(p_c<1\), since \(T_1\equiv1\) is unbounded on the infinite set \(V\), and \(p_c\ge1/d>0\), since an open self-avoiding path with \(n+1\) sites starting at \(x\) has probability at most \(d^np^{n+1}\). By (K1), \(\norm{T_p}\le M\) for \(p\le p_c\). By Theorem~\ref{thm:av}\ref{it:av-sharp}, \(\chimax(p)<\infty\) for \(p<p_c\), and by Theorem~\ref{thm:av}\ref{it:av-div} and~\eqref{eq:modified}, \(\chi_x(p)\to\infty\) as \(p\uparrow p_c\). \(L\) is the constant of Lemma~\ref{lem:types}. All constants below depend only on \(G\).

\subsection{The lower bound}

The lower bound is the usual consequence of sprinkling; its proof is in Appendix~\ref{app:routine}.

\begin{proposition}\label{prop:chi-lower}
For \(p\in(0,p_c)\),
\[
\chimax(p)\ge\frac{1-p}{d^2(p_c-p)}-\frac1d,\qquad \chi_v(p)\ge p^L\chimax(p).
\]
Hence there are \(c_1>0\) and \(p_0<p_c\) with \(\chi_v(p)\ge c_1/(p_c-p)\) for all \(v\in V\) and \(p\in[p_0,p_c)\).
\end{proposition}

\subsection{An \texorpdfstring{\(\ell^2\)}{l2} bound on the escape sum}

For a finite nonempty \(S\subseteq V\) define the \emph{escape sum}
\[
\Phi_p(S)=\sum_{s\in S}\ \sum_{b\sim s,\ b\notin S}\chi^{V\setminus S}_b(p).
\]

\begin{lemma}\label{lem:escape}
Let \(p\in(0,1]\) with \(\norm{T_p}<\infty\) and \(\chimax(p)<\infty\), and let \(S\subseteq V\) be finite and nonempty. Then
\[
\bigl(\chimin(p)-\norm{T_p}\bigr)_+^2\,|S|\le d\,\norm{T_p}^2\,\chimax(p)\,\Phi_p(S).
\]
\end{lemma}

\begin{proof}
Write \(T=T_p\). Let \(u\in S\) and \(y\notin S\) with \(u\lr y\). Take a simple open path from \(u\) to \(y\), let \(s\) be its last vertex in \(S\) and \(b\) the next vertex. Then \(b\sim s\) and \(b\notin S\); the part of the path up to \(s\) witnesses \(\{u\lr s\}\), the part from \(b\) on witnesses \(\{b\lr y\text{ in }V\setminus S\}\), and the two witnesses are disjoint. By the van den Berg--Kesten inequality (Lemma~\ref{lem:snu-tools}), applied in the balls \(B(u,R)\) and followed by \(R\to\infty\) as in the proof of Lemma~\ref{lem:sphere-split},
\[
T(u,y)\le\sum_{s\in S}\ \sum_{b\sim s,\ b\notin S}T(u,s)\,T^{V\setminus S}(b,y).
\]
Sum over \(y\notin S\) and use \(\sum_{y\notin S}T^{V\setminus S}(b,y)=\chi^{V\setminus S}_b\). With \(f(s)=\one\{s\in S\}\sum_{b\sim s,\,b\notin S}\chi^{V\setminus S}_b\) this gives
\[
\sum_{u\in S}\chi_u\le\ip{\one_S}{T\one_S}+\ip{T\one_S}{f}.
\]
By (K3) and the Cauchy--Schwarz inequality the right side is at most
\[
\norm{T}|S|+\norm{T}|S|^{1/2}\norm{f}_2\le\norm{T}|S|+\norm{T}|S|^{1/2}\bigl(\norm{f}_1\norm{f}_\infty\bigr)^{1/2},
\]
with \(\norm{f}_1=\Phi_p(S)\) and \(\norm{f}_\infty\le d\chimax\). The left side is at least \(\chimin|S|\). If \(\chimin\le\norm{T}\) there is nothing to prove; otherwise \((\chimin-\norm{T})|S|^{1/2}\le\norm{T}(d\chimax\Phi_p(S))^{1/2}\), and squaring gives the claim.
\end{proof}

Lemma~\ref{lem:escape} is the subcritical counterpart of the Cauchy--Schwarz argument in~\cite[Proposition~3.1]{H22a}, which Hutchcroft credits to A.~Godin. There the escape sum counts open edges leaving \(S\) whose far endpoint is joined to infinity off \(S\), and the bound is used above \(p_c\); here it counts the susceptibilities \(\chi^{V\setminus S}_b\) of the outer neighbours of \(S\), and it is used below \(p_c\).

\subsection{Russo's formula and the upper bound}

\begin{proposition}\label{prop:russo}
For \(p\in(0,p_c)\) and \(v\in V\), with \(D^-\chi_v(p)=\liminf_{\delta\downarrow0}\delta^{-1}(\chi_v(p+\delta)-\chi_v(p))\),
\[
D^-\chi_v(p)\ge d^{-1}\,\E_p\bigl[\Phi_p(N[C_v]);\,v\text{ open}\bigr]\ge\frac{(\chimin(p)-\norm{T_p})_+^2}{d^2\norm{T_p}^2\chimax(p)}\,\chi_v(p).
\]
\end{proposition}

\begin{proof}
The function \(\chi_v(p)=\sum_yT_p(v,y)\) is a sum of nondecreasing terms, finite for \(p+\delta<p_c\). By Fatou's lemma and Lemma~\ref{lem:russo} for the increasing events \(\{v\lr y\}\),
\[
D^-\chi_v(p)\ge\sum_{y\ne v}\sum_{z\ne v}\Pp_p(z\text{ pivotal for }\{v\lr y\})\ge\sum_{y\ne v}\sum_{z\ne v}\Pp_p(z\text{ closed and pivotal for }\{v\lr y\}).
\]
For a closed \(z\ne v\) and \(y\ne v\), \(z\) is pivotal for \(\{v\lr y\}\) exactly when \(v\) is open, \(z\in\partial C_v\) and \(y\in\hat C_z\setminus C_v\): opening \(z\) adds \(\hat C_z\) to \(C_v\) when \(z\in\partial C_v\) and changes nothing otherwise. Hence the double sum equals \(\E_p[\sum_{z\in\partial C_v}|\hat C_z\setminus C_v|]\). For \(z\in\partial C_v\), \(\hat C_z\setminus C_v\supseteq\bigcup_{b\sim z,\,b\notin N[C_v]}C_b\), because a cluster \(C_b\) with \(b\notin C_v\) is disjoint from \(C_v\). Each cluster in this union contains at most \(\deg(z)\le d\) of the vertices \(b\), so
\[
\Bigl|\bigcup_{b\sim z,\ b\notin N[C_v]}C_b\Bigr|\ge d^{-1}\sum_{b\sim z,\ b\notin N[C_v]}|C_b|.
\]

For \(p<p_c\), \(C_v\) is almost surely finite. For a finite connected \(C\ni v\), the event \(\{C_v=C\}=\{C\text{ open}\}\cap\{\partial C\text{ closed}\}\) is determined by \(\omega|_{N[C]}\), and on it \(C_b=C^{V\setminus N[C]}_b\) for every \(b\notin N[C]\), since an open path from \(b\) cannot cross the closed set \(\partial C\). By independence of \(\omega|_{V\setminus N[C]}\),
\begin{align*}
\E_p\Bigl[\sum_{z\in\partial C}\ \sum_{b\sim z,\ b\notin N[C]}|C_b|\,;\,C_v=C\Bigr]
&=\Pp_p(C_v=C)\sum_{z\in\partial C}\ \sum_{b\sim z,\ b\notin N[C]}\chi^{V\setminus N[C]}_b(p)\\
&=\Pp_p(C_v=C)\,\Phi_p(N[C]),
\end{align*}
where the last equality holds because a pair \((s,b)\) with \(s\in N[C]\), \(b\sim s\) and \(b\notin N[C]\) has \(s\in\partial C\): every neighbour of a vertex of \(C\) lies in \(N[C]\). Summing over \(C\) gives the first inequality. Lemma~\ref{lem:escape} with \(S=N[C_v]\), \(|N[C_v]|\ge|C_v|\) and \(\E_p|C_v|=\chi_v(p)\) gives the second.
\end{proof}

\begin{theorem}\label{thm:chi-upper}
Let \(p_*\in[p_c/2,p_c)\) be such that \(\chimin(p)\ge2M\) for \(p\in[p_*,p_c)\). Such \(p_*\) exists, since \(\chimin\) is nondecreasing and \(\chimin(p)\ge(p_c/2)^L\chimax(p)\to\infty\) as \(p\uparrow p_c\) by Lemma~\ref{lem:types} and Proposition~\ref{prop:chi-lower}. Then for all \(v\in V\) and \(p\in[p_*,p_c)\),
\[
\chi_v(p)\le\frac{C_\chi}{p_c-p},\qquad C_\chi:=4d^2M^2(2/p_c)^{2L}.
\]
\end{theorem}

\begin{proof}
For \(p\in[p_*,p_c)\) we have \(0<p\le\norm{T_p}\le M\), and \(t\mapsto(\chimin-t)_+^2/t^2\) is nonincreasing on \((0,\infty)\). By Proposition~\ref{prop:russo} and Lemma~\ref{lem:types},
\[
D^-\chi_v(p)\ge\frac{(\chimin-M)^2\chi_v}{d^2M^2\chimax}\ge\frac{\chimin^2\,\chi_v}{4d^2M^2\chimax}\ge\frac{p^{2L}\chimax\,\chi_v}{4d^2M^2}\ge c_*\chi_v(p)^2,\qquad c_*=\frac{(p_c/2)^{2L}}{4d^2M^2}=\frac1{C_\chi}.
\]
Let \(f=\chi_v\) on \([p_*,p_c)\): it is positive (\(f\ge p\)), finite and nondecreasing. By Lebesgue's theorem \(f\) is differentiable almost everywhere, and there \(f'=D^-f\ge c_*f^2\). The function \(h=-1/f\) is nondecreasing with \(h'=f'/f^2\ge c_*\) almost everywhere, and for a nondecreasing function \(\int_p^qh'\le h(q)-h(p)\). Hence, for \(p_*\le p<q<p_c\), \(1/f(p)\ge1/f(q)+c_*(q-p)\ge c_*(q-p)\). Let \(q\uparrow p_c\).
\end{proof}

\begin{corollary}\label{cor:chi}
For all \(v\in V\) and \(p\in[\max(p_0,p_*),p_c)\), \(c_1/(p_c-p)\le\chi_v(p)\le C_\chi/(p_c-p)\). This is~\eqref{eq:chi}.
\end{corollary}

\begin{remark}\label{rem:chi-route}
The classical proof of the upper bound~\cite{AN84}, in the form described in~\cite[(1.6)]{H22b}, derives \(d\chi/dp\ge\varepsilon(r)(1-\nabla_{p_c}(r))\chi^2\) from tree-graph bounds, where \(\nabla_{p_c}(r)\) is the open triangle at distance \(r\), and then takes \(r\) so large that \(\nabla_{p_c}(r)<1\). By Remark~\ref{rem:open-triangle} the open triangle condition holds under our standing assumptions, so that route could be followed once its diagrammatic bound is proved for sites. The argument above is an alternative: Lemma~\ref{lem:escape} controls the escape sum \(\Phi_p\) directly by the operator norm, and the only inputs are \(\norm{T_p}\le M\) and \(\chimin\ge2M\). We expect the same argument to apply to bond percolation, with \(b\) the far endpoint of an edge leaving \(S\), but we have not checked this.
\end{remark}

%% file: sec5-volume.tex
\section{The volume tail and the percolation probability}\label{sec:volume}

\subsection{Upper bounds through a perfect matching}

\begin{proposition}[Site form of {\cite[(3.8)]{H22b}}]\label{prop:dm}
For site percolation on a graph with degrees at most \(d\), all \(0<p_1<p_2<1\), \(n\ge1\) and \(v\in V\), with \(\beta_i=-\log(1-p_i)\),
\[
\Pp_{p_2}(|C_v|\ge n)\le2\,\Pp_{p_1}(|C_v|\ge n)+\frac{4(\beta_2-\beta_1)^2}{\beta_1}\bigl(1+d\,\E_{p_1}[|C_v|\wedge n]\bigr).
\]
\end{proposition}

\begin{proof}
Let \(H_V\) be the weighted graph with vertex set \(V\times\{0,1\}\), edges \(e_x=\{(x,0),(x,1)\}\) for \(x\in V\), and weights \(J\equiv1\). It is a countable perfect matching, and each of its vertices meets exactly one edge, of weight one; so it is a weighted graph in the sense of Theorem~\ref{thm:dm}, and it also satisfies the normalisation \(\sum_{e\in E^\to_o}J_e=1\) of~\cite[p.~3]{H22b}. Identify \(\{0,1\}^{E(H_V)}\) with \(\{0,1\}^V\) through \(e_x\leftrightarrow x\). Then Bernoulli-\(\beta\) percolation on \(H_V\) is \(\Pp_p\) with \(p=1-e^{-\beta}\).

Let \(A=\{|C_v|\ge n\}\), a Borel subset of \(\{0,1\}^V\). Let \(\mathsf T\) be the decision tree that queries \(v\), halts if \(v\) is closed, and otherwise keeps a found set \(\Fd\subseteq C_v\), initially \(\{v\}\), and repeats: halt if \(|\Fd|=n\); otherwise query the first unqueried vertex adjacent to \(\Fd\), in a fixed enumeration of \(V\), and add it to \(\Fd\) if it is open; halt if there is no such vertex. While \(|\Fd|<n\) there are at most \(dn\) vertices adjacent to \(\Fd\), and if \(|C_v|\ge n\) one of them is an open unqueried vertex; so \(\mathsf T\) halts after finitely many queries, once \(n\) vertices are found or after querying \(N[C_v]\) when \(|C_v|<n\). At halting, \(A\) holds if and only if \(|\Fd|=n\), a function of the observed bits; so \(\mathsf T\) Borel-computes \(A\). Every queried vertex other than \(v\) is adjacent to the final set \(\Fd\), and \(|\Fd|\le|C_v|\wedge n\), so at most \(1+d(|C_v|\wedge n)\) sites are queried and
\[
\sum_xJ_{e_x}\Rev_{\beta_1}(\mathsf T,e_x)\le1+d\,\E_{p_1}[|C_v|\wedge n].
\]
Write \(P_i=\Pp_{p_i}(A)\). Theorem~\ref{thm:dm} gives \(|P_2-P_1|^2\le((\beta_2-\beta_1)^2/\beta_1)\max(P_1,P_2)(1+d\E_{p_1}[|C_v|\wedge n])\). If \(P_2\le2P_1\) we are done. Otherwise \(\max(P_1,P_2)=P_2\) and \(P_2-P_1\ge P_2/2\), so \(P_2^2/4\le((\beta_2-\beta_1)^2/\beta_1)P_2(1+d\E_{p_1}[|C_v|\wedge n])\), that is, \(P_2\le4((\beta_2-\beta_1)^2/\beta_1)(1+d\E_{p_1}[|C_v|\wedge n])\).
\end{proof}

The bond argument of~\cite[(3.8)]{H22b} explores the cluster one edge at a time. Here the bits are sites, each site is an isolated edge of \(H_V\), and the revealment is the number of sites in the closed neighbourhood of the explored part of the cluster.

\begin{corollary}\label{cor:vol-upper}
There is \(C_1\ge1\) with \(\Pp_{p_c}(|C_v|\ge t)\le C_1t^{-1/2}\) for all real \(t>0\) and \(v\in V\).
\end{corollary}

\begin{proof}
Let \(n_0=\lceil(p_c-p_*)^{-2}\rceil\) and \(n\ge n_0\). Apply Proposition~\ref{prop:dm} with \(p_2=p_c\) and \(p_1=p_c-n^{-1/2}\in[p_*,p_c)\). Then \(\beta_2-\beta_1=\log((1-p_1)/(1-p_c))\le n^{-1/2}/(1-p_c)\), \(\beta_1\ge p_1\ge p_c/2\), and by Theorem~\ref{thm:chi-upper}, \(\E_{p_1}[|C_v|\wedge n]\le\chi_v(p_1)\le C_\chi n^{1/2}\) and \(\Pp_{p_1}(|C_v|\ge n)\le\chi_v(p_1)/n\le C_\chi n^{-1/2}\). So
\[
\Pp_{p_c}(|C_v|\ge n)\le2C_\chi n^{-1/2}+\frac{8\,n^{-1}(1+dC_\chi n^{1/2})}{p_c(1-p_c)^2}\le C'n^{-1/2}.
\]
For real \(t\ge n_0\), \(\Pp(|C_v|\ge t)=\Pp(|C_v|\ge\lceil t\rceil)\le C't^{-1/2}\); for \(0<t<n_0\) use \(\Pp\le1\le n_0^{1/2}t^{-1/2}\).
\end{proof}

\begin{corollary}\label{cor:theta-upper}
There are \(C_2,\varepsilon_0>0\) with \(\theta_v(p_c+\varepsilon)\le C_2\varepsilon\) for all \(\varepsilon\in(0,\varepsilon_0]\) and \(v\in V\). In particular \(\theta_v(p_c)=0\), and all clusters are finite \(\Pp_{p_c}\)-almost surely.
\end{corollary}

\begin{proof}
Let \(\varepsilon_0=\min(p_c-p_*,(1-p_c)/2)\), \(p_1=p_c-\varepsilon\) and \(p_2=p_c+\varepsilon\). Then \(\beta_2-\beta_1=\log((1-p_1)/(1-p_2))\le2\varepsilon/(1-p_2)\le4\varepsilon/(1-p_c)\), \(\beta_1\ge p_c/2\) and \(\E_{p_1}[|C_v|\wedge n]\le\chi_v(p_1)\le C_\chi/\varepsilon\). Since \(\chi_v(p_1)<\infty\), \(\Pp_{p_1}(|C_v|\ge n)\to0\) as \(n\to\infty\), and \(\{|C_v|=\infty\}=\bigcap_n\{|C_v|\ge n\}\). Proposition~\ref{prop:dm} gives
\[
\theta_v(p_c+\varepsilon)\le\frac{128\,\varepsilon^2}{p_c(1-p_c)^2}\Bigl(1+\frac{dC_\chi}{\varepsilon}\Bigr)\le C_2\varepsilon.
\]
Finally \(\theta_v(p_c)\le\theta_v(p_c+\varepsilon)\to0\), and almost sure finiteness of all clusters follows by countability of \(V\).
\end{proof}

The proof of Theorem~\ref{thm:chi-upper} uses only \(\chi<\infty\) below \(p_c\) and \(\norm{T_p}\le M\), so Corollary~\ref{cor:theta-upper} does not presuppose \(\theta_v(p_c)=0\).

\subsection{Lower bounds}

\begin{proposition}\label{prop:theta-lower}
There are \(c_2,\delta_2>0\) with \(\theta_v(p)\ge c_2(p-p_c)\) for all \(p\in[p_c,p_c+\delta_2]\) and \(v\in V\).
\end{proposition}

\begin{proof}
Fix \(q'\in(p_c,1)\) and a set \(F\) with one vertex in each orbit, and let \(\delta_2=q'-p_c\). By Theorem~\ref{thm:av}\ref{it:av-theta}, \(\sum_{x\in F}\Pp_p(|\tilde C_x|=\infty)\ge d_0(p-p_c)\) for \(p\in[p_c,q']\). By~\eqref{eq:modified}, \(\theta_x(p)=p\,\Pp_p(|\tilde C_x|=\infty)\), so \(\sum_{x\in F}\theta_x(p)\ge p_cd_0(p-p_c)\) and some \(x\in F\) has \(\theta_x(p)\ge p_cd_0(p-p_c)/|F|\). Lemma~\ref{lem:types} gives \(\theta_v(p)\ge p_c^{L+1}d_0(p-p_c)/|F|\).
\end{proof}

This is the step of~\cite[Section~10]{OAINU} for bonds, carried out with the site model of~\cite{AV08}.

\begin{proposition}\label{prop:vol-lower}
There are \(c_3>0\) and \(n_1\) with \(\Pp_{p_c}(|C_v|\ge n)\ge c_3n^{-1/2}\) for all \(n\ge n_1\) and \(v\in V\).
\end{proposition}

\begin{proof}
By Corollary~\ref{cor:chi} there are \(0<a\le b\) and \(s_0>0\) with \(a/s\le\chimin(p)\le\chimax(p)\le b/s\) for \(s:=p_c-p\in(0,s_0]\); take \(s_0\le p_c-\max(p_0,p_*)\). Let \(\kappa=((1+d)/(p_c-s_0))^2\), so that \(\kappa\ge\kappa_p\) and \(\E_p|C_v|^2\le\kappa\chimax(p)^3\) for these \(p\) (Lemma~\ref{lem:snu-tools}). For every integer \(N\ge1\), since \(\sum_{k>N}\Pp(X\ge k)=\E(X-N)^+\le\E X^2/(4N)\) for nonnegative integer \(X\), and \(\Pp_p(|C_v|\ge k)\le\Pp_{p_c}(|C_v|\ge k)\),
\[
\chi_v(p)\le\sum_{k=1}^N\Pp_{p_c}(|C_v|\ge k)+\frac{\kappa\chimax(p)^3}{4N}.
\]
Let \(g(s)=\kappa b^3/(2as^2)\) and \(N=\lceil g(s)\rceil\). Then \(\kappa\chimax^3/(4N)\le a/(2s)\), so \(\sum_{k\le N}\Pp_{p_c}(|C_v|\ge k)\ge a/(2s)\). Shrinking \(s_0\) so that \(g(s_0)\ge1\), we have \(N\le2g(s)=\kappa b^3/(as^2)\), hence \(1/s\ge(aN/(\kappa b^3))^{1/2}\) and
\[
\sum_{k\le N}\Pp_{p_c}(|C_v|\ge k)\ge c_4N^{1/2},\qquad c_4=\frac a2\Bigl(\frac{a}{\kappa b^3}\Bigr)^{1/2}.
\]
Let \(\eta=(c_4/(4C_1))^2\), with \(C_1\) from Corollary~\ref{cor:vol-upper}. Then \(\sum_{k\le\eta N}\Pp_{p_c}(|C_v|\ge k)\le2C_1(\eta N)^{1/2}=c_4N^{1/2}/2\), so the at most \(N\) remaining terms, each at most \(\Pp_{p_c}(|C_v|\ge\eta N)\), sum to at least \(c_4N^{1/2}/2\), and
\[
\Pp_{p_c}(|C_v|\ge\eta N)\ge\frac{c_4}{2}N^{-1/2}.
\]
As \(s\) decreases through \((0,s_0]\), \(g(s)\) increases continuously from \(g(s_0)\) to \(\infty\), so \(N=\lceil g(s)\rceil\) takes every integer value at least \(\lceil g(s_0)\rceil\). Given \(n\ge n_1:=\eta\lceil g(s_0)\rceil\), choose \(s\) with \(N=\lceil n/\eta\rceil\). Then \(\eta N\ge n\) and \(\Pp_{p_c}(|C_v|\ge n)\ge(c_4/2)(n/\eta+1)^{-1/2}\ge c_3n^{-1/2}\), with \(c_3=(c_4/2)(\eta/2)^{1/2}\), since \(n\ge n_1\ge\eta\).
\end{proof}

Corollaries~\ref{cor:vol-upper} and~\ref{cor:theta-upper} and Propositions~\ref{prop:theta-lower} and~\ref{prop:vol-lower} give~\eqref{eq:theta} and~\eqref{eq:vol}.

%% file: sec6-intrinsic.tex
\section{The intrinsic radius}\label{sec:radint}

\subsection{Exploration of intrinsic balls in a domain}\label{sec:exploration}

Fix a domain \(D\subseteq V\) and \(w\in D\). For \(j\ge0\) let \(\cB_j=\{y:\dint^D(w,y)\le j\}\), which is empty if \(w\) is closed, let \(\Sigma_j=\cB_j\setminus\cB_{j-1}\) be the intrinsic sphere (with \(\cB_{-1}=\emptyset\)), and define the \emph{explored sets}
\[
\Ex_0=\{w\},\qquad \Ex_j=\{w\}\cup\cB_{j-1}\cup(\partial\cB_{j-1}\cap D)\quad(j\ge1).
\]
\begin{enumerate}[label=(E\arabic*)]
\item\label{it:E1} \(\cB_j\subseteq\Ex_j\) and \(\Ex_j\subseteq\Ex_{j+1}\). (A closed vertex of \(\partial\cB_{j-1}\cap D\) is adjacent to \(\cB_{j-1}\subseteq\cB_j\) and not in \(\cB_j\), so it lies in \(\partial\cB_j\cap D\); an open one lies in \(\cB_j\).)
\item\label{it:E2} If \(\omega'=\omega\) on \(\Ex_j(\omega)\), then \(\cB_i(\omega')=\cB_i(\omega)\) and \(\Ex_i(\omega')=\Ex_i(\omega)\) for all \(i\le j\). (Induction on \(i\): \(\cB_0\) depends only on \(\omega(w)\); \(\cB_i\) is \(\cB_{i-1}\) together with the open sites of \(\partial\cB_{i-1}\cap D\), and \(\partial\cB_{i-1}\cap D\subseteq\Ex_i\subseteq\Ex_j\).)
\item\label{it:E3} Every open \(y\) with \(\dint^D(w,y)\ge j+1\), including \(\dint^D(w,y)=\infty\), lies outside \(\Ex_j\). (The open sites of \(\Ex_j\) are \(w\), the vertices of \(\cB_{j-1}\) and the open sites of \(\partial\cB_{j-1}\cap D\), all of them in \(C^D_w\) at intrinsic distance at most \(j\) from \(w\).)
\end{enumerate}
By~\ref{it:E2}, for a finite \(W\subseteq V\) and \(\xi\in\{0,1\}^W\) the event \(\{\Ex_j=W,\ \omega|_W=\xi\}\) is either empty or equal to \(\{\omega|_W=\xi\}\). Conditionally on it, \(\omega|_{V\setminus W}\) is therefore i.i.d.\ Bernoulli. Let \(\cF_j\) be the \(\sigma\)-field generated by these events; \(\Ex_j\) is finite, since \(\cB_{j-1}\subseteq B(w,j-1)\).

For \(s\ge0\) let \(\cH(s;D,w)=\{\radint(C^D_w)\ge s\}\). As in the proof of Lemma~\ref{lem:thinning}, \(\cH(s;D,w)=\{\text{there is }y\text{ with }\dint^D(w,y)=s\}\). Following Kozma and Nachmias~\cite{KN09}, define
\[
\Gamma(s)=\sup_{D\subseteq V,\ w\in D}\Pp_{p_c}\bigl(\cH(s;D,w)\bigm|w\text{ open}\bigr),
\]
which is nonincreasing in \(s\) and at most \(1\). This is the quantity of~\cite{KN09}, with induced subgraphs in place of edge subgraphs and the root conditioned to be open.

\subsection{The upper bound}

\begin{theorem}[Site form of {\cite[Theorem~1.2(ii)]{KN09}}]\label{thm:radint-upper}
With \(C_1\) from Corollary~\ref{cor:vol-upper}, fix \(A\ge1\) with \(A^{1/3}\ge27+C_1/p_c\). Then \(\Gamma(r)\le3A/r\) for every \(r\ge1\). In particular \(\Pp_{p_c}(\radint(C^D_w)\ge r)\le3Ap_c/r\) for every domain \(D\), every \(w\in D\) and every \(r\ge1\).
\end{theorem}

\begin{proof}
We show \(\Gamma(3^k)\le A3^{-k}\) for \(k\ge0\) by induction; \(k=0\) holds since \(\Gamma\le1\le A\). Let \(k\ge1\), put \(\varepsilon=A^{-4/3}\), and fix \(D\) and \(w\in D\). In this proof all probabilities are \(\Pp_{p_c}(\cdot\mid w\text{ open})\). Then
\[
\Pp(\cH(3^k;D,w))\le\Pp(|C^D_w|>\varepsilon9^k)+\Pp(\cH(3^k;D,w),\ |C^D_w|\le\varepsilon9^k).
\]
Since \(C^D_w\subseteq C_w\), the first term is at most \(C_1(\varepsilon9^k)^{-1/2}/p_c\) by Corollary~\ref{cor:vol-upper}.

For the second term, let \(J\) be the least \(j\in[3^{k-1},2\cdot3^{k-1}]\) with \(|\Sigma_j|\le\varepsilon3^{k+1}\), and \(J=\infty\) if there is none. The \(3^{k-1}+1\) spheres \(\Sigma_j\) in this range are disjoint subsets of \(C^D_w\), so \(J<\infty\) on \(\{|C^D_w|\le\varepsilon9^k\}\). The event \(\{J=j\}\) lies in \(\cF_j\), and so does \(\Sigma_j\). On \(\cH(3^k;D,w)\cap\{J=j\}\), take \(y\) with \(\dint^D(w,y)=3^k\), an open geodesic \(\gamma\) in \(D\) from \(w\) to \(y\), and \(x=\gamma_j\in\Sigma_j\). By~\ref{it:E3}, \(\gamma_{j+1},\dots,\gamma_{3^k}\notin\Ex_j\), so in the domain \(D_x:=(D\setminus\Ex_j)\cup\{x\}\) the path \(\gamma[j,3^k]\) is open, and
\[
\dint^{D_x}(x,y)\ge\dint^D(x,y)\ge3^k-j\ge3^{k-1}.
\]
Thus \(\cH(3^{k-1};D_x,x)\) holds for some \(x\in\Sigma_j\). Given \(\cF_j\) on \(\{J=j\}\), each \(x\in\Sigma_j\) is open, \(D_x\) is fixed, and \(\cH(3^{k-1};D_x,x)\) depends only on \(\omega|_{D\setminus\Ex_j}\) and on \(\omega(x)=1\); its conditional probability is therefore \(\Pp_{p_c}(\cH(3^{k-1};D_x,x)\mid x\text{ open})\le\Gamma(3^{k-1})\). A union bound over \(x\in\Sigma_j\) gives
\[
\Pp(\cH(3^k;D,w),\ |C^D_w|\le\varepsilon9^k)\le\sum_j\Pp(J=j,\ \Sigma_j\ne\emptyset)\,\varepsilon3^{k+1}\,\Gamma(3^{k-1})\le\varepsilon3^{k+1}\,\Gamma(3^{k-1})^2,
\]
because the disjoint events \(\{J=j,\ \Sigma_j\ne\emptyset\}\), \(j\ge3^{k-1}\), are contained in \(\cH(3^{k-1};D,w)\). By the induction hypothesis,
\[
\Pp(\cH(3^k;D,w))\le\Bigl(\frac{C_1\varepsilon^{-1/2}}{p_c}+27\varepsilon A^2\Bigr)3^{-k}=\Bigl(\frac{C_1}{p_c}+27\Bigr)A^{2/3}3^{-k}\le A3^{-k}.
\]
Take the supremum over \(D\) and \(w\). For \(3^{k-1}\le r<3^k\), \(\Gamma(r)\le\Gamma(3^{k-1})\le A3^{1-k}\le3A/r\). Finally \(\Pp_{p_c}(\cH(r;D,w))=p_c\Pp_{p_c}(\cH(r;D,w)\mid w\text{ open})\), since \(\cH(r;D,w)\subseteq\{w\text{ open}\}\).
\end{proof}

The changes from~\cite[Section~3.2]{KN09} are the site explored set \(\Ex_j=\{w\}\cup N_D[\cB_{j-1}]\), where the bond proof uses the edges needed to determine the intrinsic ball; the continuation domain \((D\setminus\Ex_j)\cup\{x\}\); and the conditioning on the root being open, which costs the factor \(1/p_c\) in the volume term. The volume input of~\cite{KN09}, the Barsky--Aizenman bound~\cite{BA91} in the form~\cite[(3.7)]{KN09}, is replaced by Corollary~\ref{cor:vol-upper}.

\subsection{The lower bound}

The lower bound follows from Proposition~\ref{prop:theta-lower} by thinning, as in~\cite[Proposition~4.2]{H22a}; the proof is in Appendix~\ref{app:routine}.

\begin{corollary}\label{cor:radint-lower}
There are \(c_5>0\) and \(r_0\) with \(\Pp_{p_c}(\radint(C_v)\ge r)\ge c_5/r\) for all \(r\ge r_0\) and \(v\in V\).
\end{corollary}

Theorem~\ref{thm:radint-upper} and Corollary~\ref{cor:radint-lower} give~\eqref{eq:radint}.

%% file: sec7-extrinsic.tex
\section{The extrinsic radius}\label{sec:radext}

For \(p\in[0,1]\) and integers \(0\le n\le m\) define the symmetric kernels
\[
\sB^{\mathrm{int}}_{p,n}(u,w)=\Pp_p(\dint(u,w)\le n),\qquad \sS^{\mathrm{int}}_{p,n}(u,w)=\Pp_p(\dint(u,w)=n),
\]
\[
\sA^{\mathrm{int}}_{p,n,m}(u,w)=\Pp_p(n\le\dint(u,w)\le m),\qquad \sC^{\mathrm{int}}_{p,n}(u,w)=\Pp_p(n\le\dint(u,w)<\infty).
\]
All of them are \(\pre T_p\), and \(\sum_{r=n}^m\sS^{\mathrm{int}}_{p,r}=\sA^{\mathrm{int}}_{p,n,m}\). The kernel \(\sC^{\mathrm{int}}_{p,n}\) is the site form of the kernel of~\cite[Proposition~3.2]{H20}.

\begin{lemma}[Site form of {\cite[Lemma~3.4]{H20}}]\label{lem:int-split}
Let \(G\) be connected and locally finite, \(p\in(0,1]\) and \(n,m\ge0\). Then
\[
\sA^{\mathrm{int}}_{p,n,n+m}\pre p^{-1}\,\sS^{\mathrm{int}}_{p,n}\,\sB^{\mathrm{int}}_{p,m}.
\]
\end{lemma}

\begin{proof}
Fix \(u,w\) and let \(F=B(u,n+m)\). Every event below is determined by the states of the sites of \(F\): an event \(\{\dint(a,b)\le k\}\) with \(\dist(u,a)+k\le n+m\) is determined by the sites of \(B(a,k)\subseteq F\), because every path of length at most \(k\) from \(a\) stays in \(B(a,k)\). In particular this applies to \(\{n\le\dint(u,w)\le n+m\}=\{\dint(u,w)\le n+m\}\setminus\{\dint(u,w)\le n-1\}\), and, for \(x\in B(u,n)\), to \(\{\dint(u,x)=n\}\) and \(\{\dint(x,w)\le m\}\).

For the root \(u\) use the exploration of Section~\ref{sec:exploration} with \(D=V\): \(\cB_i\) and \(\Ex_i\) are the intrinsic balls and explored sets of \(u\), and \(\Ex_{-1}:=\emptyset\). Note \(\Ex_{n-1}\subseteq B(u,n-1)\subseteq F\). On \(\{n\le\dint(u,w)\le n+m\}\) let \(k=\dint(u,w)\), take an open geodesic \(\gamma=(\gamma_0=u,\dots,\gamma_k=w)\), and put \(x=\gamma_n\in B(u,n)\). Then \(\dint(u,x)=n\) and \(\dint(x,w)\le k-n\le m\); and \(\gamma\subseteq B(u,k)\subseteq F\). Let \(A_1=\{\dint(u,x)=n\}\) and \(A_2=\{\dint(x,w)\le m\}\), both contained in \(\{x\text{ open}\}\), and put \(K_1=\Ex_{n-1}\) and \(K_2=\{\gamma_{n+1},\dots,\gamma_k\}\).
\begin{itemize}
\item \emph{Disjointness.} By~\ref{it:E3} the open sites of \(K_1\) are at intrinsic distance at most \(n-1\) from \(u\), while \(x\) and the sites of \(K_2\) are open at intrinsic distance at least \(n\). So \(K_1\), \(K_2\) and \(\{x\}\) are pairwise disjoint.
\item \emph{\(K_1\) forces \(A_1\).} Let \(\omega'(x)=1\) and \(\omega'=\omega\) on \(K_1\). If \(n=0\), then \(x=u\) and \(\dint^{\omega'}(u,u)=0\). If \(n\ge1\), \ref{it:E2} gives \(\cB_{n-1}(\omega')=\cB_{n-1}(\omega)\), which does not contain \(x\), while \(x\) is adjacent to \(\gamma_{n-1}\in\cB_{n-1}\) and open in \(\omega'\); so \(\dint^{\omega'}(u,x)=n\).
\item \emph{\(K_2\) forces \(A_2\).} If \(\omega'(x)=1\) and \(\omega'=\omega\) on \(K_2\), the path \(\gamma[n,k]\) is \(\omega'\)-open, so \(\dint^{\omega'}(x,w)\le k-n\le m\).
\end{itemize}
Hence \(\{n\le\dint(u,w)\le n+m\}\subseteq\bigcup_{x\in B(u,n)}\bigl(A_1(u,x)\splitat{x}A_2(x,w)\bigr)\) as events in \(\{0,1\}^F\), and Lemma~\ref{lem:split} gives
\[
\sA^{\mathrm{int}}_{p,n,n+m}(u,w)\le p^{-1}\sum_x\sS^{\mathrm{int}}_{p,n}(u,x)\,\sB^{\mathrm{int}}_{p,m}(x,w).\qedhere
\]
\end{proof}

The bond proof~\cite[Lemma~3.4]{H20} again splits at a vertex into edge-disjoint pieces. For sites, Lemma~\ref{lem:split} pays \(1/p\) for the shared site, and the witness for \(\{\dint(u,x)=n\}\) is the explored set \(\Ex_{n-1}\), which certifies that \(x\) is not closer. That event is not increasing, so Reimer's inequality is needed.

\begin{proposition}[Site form of {\cite[Proposition~3.2]{H20}}]\label{prop:int-decay}
Let \(G\) be connected and locally finite and \(p\in(0,1]\) with \(\norm{T_p}<\infty\), and let \(n=\lceil e\norm{T_p}/p\rceil-1\). Then for all \(N\ge0\),
\[
\norm{\sC^{\mathrm{int}}_{p,N}}\le\frac{e^2}{e-1}\,\norm{T_p}\,e^{-N/n}.
\]
\end{proposition}

\begin{proof}
Drop \(p\) from the notation. For \(k\ge1\) and \((k-1)n\le r\le kn\), Lemma~\ref{lem:int-split} and \(\sB^{\mathrm{int}}\pre T\) give
\[
\sA^{\mathrm{int}}_{kn,(k+1)n}\pre\sA^{\mathrm{int}}_{r,(k+1)n}\pre p^{-1}\sS^{\mathrm{int}}_r\sB^{\mathrm{int}}_{(k+1)n-r}\pre p^{-1}\sS^{\mathrm{int}}_rT,
\]
and, all kernels being symmetric, also \(\sA^{\mathrm{int}}_{kn,(k+1)n}\pre p^{-1}T\sS^{\mathrm{int}}_r\). Averaging over the \(n+1\) values of \(r\),
\(\sA^{\mathrm{int}}_{kn,(k+1)n}\pre((n+1)p)^{-1}\,T\,\sA^{\mathrm{int}}_{(k-1)n,kn}\), so \(\norm{\sA^{\mathrm{int}}_{kn,(k+1)n}}\le e^{-1}\norm{\sA^{\mathrm{int}}_{(k-1)n,kn}}\) and \(\norm{\sA^{\mathrm{int}}_{kn,(k+1)n}}\le e^{-k}\norm{\sA^{\mathrm{int}}_{0,n}}\le e^{-k}\norm{T}\). Since \(\sC^{\mathrm{int}}_N\pre\sum_{k\ge\lfloor N/n\rfloor}\sA^{\mathrm{int}}_{kn,(k+1)n}\), (K5) gives
\(\norm{\sC^{\mathrm{int}}_N}\le\norm{T}e^{-\lfloor N/n\rfloor}e/(e-1)\le(e^2/(e-1))\norm{T}e^{-N/n}\).
\end{proof}

\begin{theorem}\label{thm:radext}
Under the standing assumptions of Section~\ref{sec:chi} there are \(0<c_6\le C_6\) and \(n_2\) with
\[
\frac{c_6}{n}\le\Pp_{p_c}(\radext(C_v)\ge n)\le\frac{C_6}{n}\qquad\text{for all }n\ge n_2\text{ and }v\in V.
\]
\end{theorem}

\begin{proof}
The upper bound follows from \(\radext\le\radint\) and Theorem~\ref{thm:radint-upper}. For the lower bound we follow~\cite[proof of Theorem~3.1]{H20}. Let \(n_c=\lceil eM/p_c\rceil-1\), \(K=n_c(1+\tfrac12\log(d+1))\) and \(m=\lceil Kn\rceil\). By Corollary~\ref{cor:theta-upper}, \(C_v\) is almost surely finite, so on \(\{\radint(C_v)\ge m,\ \radext(C_v)\le n-1\}\) some \(u\in C_v\cap B(v,n-1)\) has \(\dint(v,u)\ge m\). By (K3), Proposition~\ref{prop:int-decay} at \(p_c\) and \(|B(v,n-1)|\le(d+1)^{n-1}\),
\begin{align*}
\Pp_{p_c}(\radint(C_v)\ge m,\ \radext(C_v)\le n-1)
&\le\ip{\delta_v}{\sC^{\mathrm{int}}_{p_c,m}\one_{B(v,n-1)}}\le\norm{\sC^{\mathrm{int}}_{p_c,m}}(d+1)^{n/2}\\
&\le\frac{e^2M}{e-1}e^{-m/n_c}(d+1)^{n/2}\le\frac{e^2M}{e-1}e^{-n}.
\end{align*}
Hence, by Corollary~\ref{cor:radint-lower}, for \(n\) large,
\[
\Pp_{p_c}(\radext(C_v)\ge n)\ge\frac{c_5}{m}-\frac{e^2M}{e-1}e^{-n}\ge\frac{c_5}{2Kn}-\frac{e^2M}{e-1}e^{-n}\ge\frac{c_6}{n}.\qedhere
\]
\end{proof}

Theorem~\ref{thm:radext} is~\eqref{eq:radext}.

%% file: sec8-proofs.tex
\section{Proofs of the main theorems and discussion}\label{sec:assembly}

\subsection{Proofs of Theorems~\ref{thm:main} and~\ref{thm:conditional}}

\begin{proof}[Proof of Theorem~\ref{thm:conditional}]
Part~\ref{it:general} is Proposition~\ref{prop:expdecay}; since it applies to every \(p\in(0,\ptwo)\), it also gives \(\ptwo\le\pexp\).

For part~\ref{it:cond}, replace \(G\) by its underlying simple graph (Section~\ref{sec:conventions}); the standing assumptions of Section~\ref{sec:chi} then hold, and in particular \(p_c<1\). Lemma~\ref{lem:sprinkling} gives \(p_c<\ptwo\), and Corollary~\ref{cor:expdecay} gives~\ref{it:expdecay}. Proposition~\ref{prop:triangle} gives~\ref{it:triangle}. In~\ref{it:exponents}, \eqref{eq:chi} is Corollary~\ref{cor:chi}; \eqref{eq:theta} is Corollary~\ref{cor:theta-upper} with Proposition~\ref{prop:theta-lower}; \eqref{eq:vol} is Corollary~\ref{cor:vol-upper} with Proposition~\ref{prop:vol-lower}; \eqref{eq:radint} is Theorem~\ref{thm:radint-upper} with Corollary~\ref{cor:radint-lower}; and \eqref{eq:radext} is Theorem~\ref{thm:radext}. All constants depend only on \(G\): through \(d\), \(L\), \(p_c\), \(M=\norm{T_{p_c}}\), the number of orbits and the constants of Theorem~\ref{thm:av}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Section~\ref{sec:conventions} we may take \(G\) simple. By Theorem~\ref{thm:snu}, \(\norm{T_{p_c}}<\infty\), so Theorem~\ref{thm:conditional}\ref{it:cond} applies.
\end{proof}

\subsection{What changes for sites}

For the reader who knows the bond proofs, we collect the changes in one place.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Shared vertex in path splittings} (Lemmas~\ref{lem:sphere-split} and~\ref{lem:int-split}). The bond proofs split an open path into edge-disjoint pieces through a vertex; for sites the pieces share that vertex. Conditioning it open (Lemma~\ref{lem:split}) restores disjointness of the witnesses at a factor \(1/p\), so the decay rates become \(p/(e\norm{T_p})\) instead of \(1/(e\norm{T_p})\).
\item \emph{Pivotal sites are closed boundary sites} (Proposition~\ref{prop:russo}). Opening a closed \(z\in\partial C_v\) can attach up to \(d\) foreign clusters at once; counting them through the neighbours \(b\) of \(z\) costs a factor \(1/d\).
\item \emph{Deleted domains} are \(V\setminus N[C]\) (Proposition~\ref{prop:russo}), and the escape sum runs over pairs \((s,b)\) with \(s\in S\), \(b\sim s\) and \(b\notin S\) (Lemma~\ref{lem:escape}).
\item \emph{Explored sets} of intrinsic balls are \(\{w\}\cup N_D[\cB_{j-1}]\) (Theorem~\ref{thm:radint-upper}, Lemma~\ref{lem:int-split}), and conditioning on the root being open costs \(1/p_c\).
\item \emph{Root state.} The identity \(\Pp_p(|C_x|=n)=p\,\Pp_p(|\tilde C_x|=n)\) converts the modified clusters of~\cite{AV08} (Proposition~\ref{prop:theta-lower}).
\item \emph{Revealment} of the cluster exploration is at most \(1+d\,\E[|C_v|\wedge n]\) (Proposition~\ref{prop:dm}).
\end{enumerate}

\subsection{Further remarks}

\paragraph{Bond percolation.} Bond percolation on \(G\) is site percolation on the line graph \(L(G)\), which is quasi-transitive with \(h_V(L(G))\ge h_V(G)/d\) when \(G\) is~\cite[Corollary~1.2]{SNU}, and bond clusters of \(G\) are site clusters of \(L(G)\). Applying Theorem~\ref{thm:main} to \(L(G)\) and comparing sizes, radii and distances between \(G\) and \(L(G)\) should recover the bond statements of~\cite[Corollary~1.3]{OAINU}; we have not checked the comparison and do not use it.

\paragraph{Constants.} Theorem~\ref{thm:chi-upper} gives the upper bound in~\eqref{eq:chi} with the explicit constant \(C_\chi=4d^2M^2(2/p_c)^{2L}\), polynomial in \(M=\norm{T_{p_c}}\).

\paragraph{Open problems.} The amplitudes of~\eqref{eq:chi}--\eqref{eq:radext} are not addressed: we do not know whether, for instance, \((p_c-p)\chi_v(p)\) converges as \(p\uparrow p_c\). Nor do we know whether the escape-sum argument of Section~\ref{sec:chi} extends to settings where only the triangle condition, and not the operator bound, is available.

%% file: appA-routine.tex
\section{Routine estimates}\label{app:routine}

\begin{proof}[Proof of Lemma~\ref{lem:types}]
Choose \(y'\) in the orbit of \(y\) with \(l:=\dist(x,y')\le L\), and a path \(x=z_0,\dots,z_l=y'\). For every \(w\), \(\{z_0,\dots,z_{l-1}\text{ open}\}\cap\{y'\lr w\}\subseteq\{x\lr w\}\), so Harris's inequality (Lemma~\ref{lem:snu-tools}) gives \(T_p(x,w)\ge p^lT_p(y',w)\). Sum over \(w\) and use \(\chi_{y'}=\chi_y\) and \(p^l\ge p^L\). The same argument with \(\{|C_{y'}|=\infty\}\) in place of \(\{y'\lr w\}\) gives the bound for \(\theta\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:russo}]
Couple the parameters through independent uniform labels \(U_z\), \(z\in V\), with \(\omega_q(z)=\one\{U_z\le q\}\). Since \(A\) is increasing, \(\Pp_{p+\delta}(A)-\Pp_p(A)=\Pp(\omega_{p+\delta}\in A,\ \omega_p\notin A)\). Fix a finite \(F\subseteq V\) and let \(E_z=\{z\text{ pivotal for }A\text{ at }\omega_p\}\cap\{p<U_z\le p+\delta\}\). Pivotality of \(z\) depends only on \((U_y)_{y\ne z}\), so \(\Pp(E_z)=\delta\,\Pp_p(z\text{ pivotal})\). On \(E_z\), \(\omega_p=(\omega_p)_z\notin A\) and \(\omega_{p+\delta}\ge(\omega_p)^z\in A\). Since \(\Pp(E_z\cap E_{z'})\le\delta^2\) for \(z\ne z'\), the Bonferroni inequality gives
\[
\Pp_{p+\delta}(A)-\Pp_p(A)\ge\Pp\Bigl(\bigcup_{z\in F}E_z\Bigr)\ge\delta\sum_{z\in F}\Pp_p(z\text{ pivotal})-|F|^2\delta^2.
\]
Divide by \(\delta\), let \(\delta\downarrow0\), and then let \(F\uparrow V\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:chi-lower}]
Let \(a=(p_c-p)/(1-p)\), so that \(p+(1-p)a=p_c\). Apply the row-sum norm \(R\) to Lemma~\ref{lem:sprinkling}: \(R(I+T_p\Adj)\le1+d\chimax(p)\), \(R(\Adj(I+T_p\Adj))\le d(1+d\chimax(p))\) and \(R(I+\Adj T_p)\le1+d\chimax(p)\). If \(ad(1+d\chimax(p))<1\), the series converges in \(R\) and \(\chimax(p_c)=R(T_{p_c})<\infty\), contradicting Theorem~\ref{thm:av}\ref{it:av-div}. Hence \(ad(1+d\chimax(p))\ge1\), which rearranges to the first bound. The second is Lemma~\ref{lem:types}. The first bound gives \(\chimax(p)\ge(1-p_c)/(2d^2(p_c-p))\) for \(p\) close to \(p_c\), and the second then gives the last assertion with \(c_1=(p_c/2)^L(1-p_c)/(2d^2)\).
\end{proof}

\begin{lemma}[Thinning]\label{lem:thinning}
For \(0<p\le q\le1\), integers \(r\ge0\) and \(v\in V\),
\(\Pp_p(\radint(C_v)\ge r)\ge(p/q)^{r+1}\,\Pp_q(\radint(C_v)\ge r)\).
\end{lemma}

\begin{proof}
Couple \(\omega_p\le\omega_q\) through uniform labels; given \(\omega_q\), each \(\omega_q\)-open site is \(\omega_p\)-open independently with probability \(p/q\). On \(\{\radint(C_v)\ge r\}\) in \(\omega_q\) there is \(y\) with \(\dint^{\omega_q}(v,y)=r\) exactly: take a vertex at intrinsic distance at least \(r\), or arbitrarily far if the supremum is infinite, and the vertex at distance \(r\) on a geodesic to it. Choose \(y\) and a geodesic \(\gamma\) of \(r+1\) sites by a fixed deterministic rule. With conditional probability \((p/q)^{r+1}\), \(\gamma\) is \(\omega_p\)-open; then \(y\in C_v(\omega_p)\), and \(\dint^{\omega_p}(v,y)\ge\dint^{\omega_q}(v,y)=r\) because closing sites does not shorten open paths.
\end{proof}

This is the coupling form of the derivative bound in~\cite[proofs of Lemma~2.1 and Proposition~4.2]{H22a}.

\begin{proof}[Proof of Corollary~\ref{cor:radint-lower}]
Let \(r_0\) be such that \(q:=p_c(1+1/(r+1))\le p_c+\delta_2\) for \(r\ge r_0\), with \(\delta_2\) from Proposition~\ref{prop:theta-lower}. An infinite cluster of a locally finite graph has infinite intrinsic radius, so \(\Pp_q(\radint(C_v)\ge r)\ge\theta_v(q)\ge c_2p_c/(r+1)\) by Proposition~\ref{prop:theta-lower}. Lemma~\ref{lem:thinning} with \(p=p_c\) gives
\[
\Pp_{p_c}(\radint(C_v)\ge r)\ge\Bigl(1+\frac1{r+1}\Bigr)^{-(r+1)}\frac{c_2p_c}{r+1}\ge\frac{c_2p_c}{e(r+1)}\ge\frac{c_5}{r}
\]
with \(c_5=c_2p_c/(2e)\).
\end{proof}